\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newenvironment{keywords}{\par\smallskip\noindent\small\textbf{Keywords.}\enspace}{\par}
\newenvironment{MSCcodes}{\par\smallskip\noindent\small\textbf{MSC codes.}\enspace}{\par}
\newcommand{\email}[1]{\href{mailto:#1}{\texttt{#1}}}
\newcommand{\funding}[1]{\space #1}
\newcommand{\DThreeBreak}{\allowbreak}
\newcommand{\ind}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\file}[1]{\texttt{#1}}
\date{}
\title{The asymptotic maximum number of edges in diameter-three-critical graphs\thanks{Submitted to the \emph{SIAM Journal on Discrete Mathematics}.
\funding{This work was supported by the National Natural Science Foundation of China (grant 12671419) and the Natural Science Foundation of Shandong Province (grant ZR2024MA073).}}}
\author{Guangfu Wang\thanks{School of Mathematics and Information Sciences, Yantai University, Yantai, Shandong 264005, China (\email{gfwang@ytu.edu.cn}, \email{gao15848002486@163.com}).}
\and Wanqi Gao\footnotemark[2]}
\hypersetup{pdftitle={The asymptotic maximum number of edges in diameter-three-critical graphs},pdfauthor={Guangfu Wang and Wanqi Gao}}
\begin{document}
\maketitle

\begin{abstract}
A graph $G$ of diameter three is called diameter-three-critical if the deletion of any edge of $G$ increases its diameter. We prove that the maximum number of edges of such a graph of order $n$ is $(1/8+o(1))n^2$. The same holds if $G$ is required to be nonbipartite. This settles the asymptotic form of the conjecture of Krishnamoorthy and Nandakumar for diameter three. In the proof we associate with each vertex a matching determined by certain paths of length two. We show how a sufficiently large family of pairs common to many of these matchings gives the required bound. To obtain such a family, allowing a small number of missing incidences, we vary the multiplicities of the vertices and count configurations of bounded order. The proof is computer-assisted and includes six integer certificates.
\end{abstract}


\section{Introduction}
All graphs considered in this paper are finite, simple and undirected. For a graph $G$, let $V(G)$ and $E(G)$ denote its vertex set and edge set, respectively, and put $e(G)=|E(G)|$. We denote the distance between $u$ and $v$ by $d(u,v)$ and put $d(u,v)=\infty$ if they are in different components. A graph $G$ of diameter $k$ is called \emph{diameter-$k$-critical} if $\operatorname{diam}(G-e)>k$ for every $e\in E(G)$.

Let $M_k(n)$ be the maximum number of edges of a diameter-$k$-critical graph of order $n$. For $k=2$ the Murty--Simon conjecture states that the balanced complete bipartite graph is the unique graph attaining $M_2(n)$. This was proved by F\"uredi \cite{Furedi} for sufficiently large $n$ and by Das and Fox \cite[Theorem~1.1]{DF} for all $n\ge3$.

For $k\ge3$, Krishnamoorthy and Nandakumar \cite{KN} gave counterexamples to a conjecture of Caccetta and H\"aggkvist \cite{CH} and proposed another class of graphs as extremal. We describe their construction for $k=3$. Partition the vertex set into $\{u\}$ and three nonempty sets $Z=\{z_1,\ldots,z_t\}$, $Y=\{y_1,\ldots,y_t\}$ and $X$, where $|X|=n-2t-1$. Join $u$ to each $z_i$, $z_i$ to $y_i$, and each $y_i$ to all vertices of $X$. The resulting graph is bipartite and diameter-three-critical \cite[Construction~1.6 and Lemma~3.2]{LM}. For $n\ge6$, choosing $t$ nearest to $(n+1)/4$ gives $t(n+1-2t)=\lfloor(n+1)^2/8\rfloor$ edges.

For even $n=2t\ge6$ a nonbipartite graph has the same number of edges. Indeed, as observed by Loh and Ma \cite[before Theorem~1.8]{LM}, attaching a leaf to each vertex of $K_t$ gives a diameter-three-critical graph with $\binom t2+t=\lfloor(n+1)^2/8\rfloor$ edges. For $n=2t+1$ attach one more leaf to a clique vertex. This preserves the diameter and the unique shortest paths between the old leaves, and adds a bridge. The number of edges is then $(n^2+7)/8$.

Let $M_3^{\rm nb}(n)$ be the maximum under the additional assumption that the graph is nonbipartite. Thus $M_3^{\rm nb}(n)\ge n^2/8$ for $n\ge6$. On the other hand, Loh and Ma \cite[Theorem~1.8]{LM} showed that $M_3(n)\le n^2/6+o(n^2)$. Wang, Zhang, and Zhu \cite[Proposition~1 and Theorem~2]{WZZ} gave further examples and obtained the same upper bound as a consequence of their estimate $M_k(n)\le n^2/(2k)+o(n^2)$ for fixed $k\ge3$. We thus have
\[
 \frac18\le \liminf_{n\to\infty}\frac{M_3^{\rm nb}(n)}{n^2}
 \le \limsup_{n\to\infty}\frac{M_3(n)}{n^2}\le\frac16 .
\]
We show that the upper bound $1/6$ can be replaced by $1/8$. In particular, both constructions are asymptotically extremal.

\begin{theorem}\label{main}
The maximum numbers of edges in diameter-three-critical graphs of order $n$ and in the nonbipartite members of this class satisfy
\[
 \lim_{n\to\infty}\frac{M_3(n)}{n^2}
 =\lim_{n\to\infty}\frac{M_3^{\rm nb}(n)}{n^2}=\frac18 .
\]
\end{theorem}

Theorem~\ref{main} leaves open the conjectured equality $M_3(n)=\lfloor(n+1)^2/8\rfloor$ for all sufficiently large $n$.

We first point out a difficulty with the counting argument in \cite{LM}. Let $D(H)$ denote the number of unordered pairs of distinct vertices of $H$ having no common neighbor. Given a diameter-three-critical graph $G$ of order $n$, Loh and Ma \cite[Section~6.3]{LM} obtain a spanning subgraph $H$ by deleting $o(n^2)$ edges and use the inequalities
\[
 D(H)\ge 2e(H)-o(n^2),\qquad e(H)+D(H)\le n^2/2 .
\]
The latter holds for every graph $H$ by a lemma of F\"uredi \cite[Lemma~2.1]{Furedi}. Replacing 2 by 3 in the former would give Theorem~\ref{main}.

In fact, no constant greater than 2 works for all $G$, whatever the choice of $H$ subject to the above restriction. In the first construction take $|X|=dt$, where $d\ge2$ is a fixed integer. Put $r=dt^2-e_H(X,Y)=o(t^2)$, where $e_H(X,Y)$ counts edges between $X$ and $Y$. Let $(U,V)$ be $(X,Y)$ or $(Y,X)$. If two vertices in $U$ have no common neighbor, the sum of their numbers of nonneighbors in $V$ is at least $|V|$. Summing over such pairs counts each missing edge at most $|U|-1$ times. Thus
\[
 D(H)\le\binom n2-\binom{dt}2-\binom t2+
 \left(\frac{dt-1}t+\frac{t-1}{dt}\right)r .
\]
Since $n=(d+2)t+1$ and $e(H)=dt^2+o(t^2)$, it follows that $D(H)/e(H)\le 2+3/(2d)+o(1)$. Keeping just the edges between $X$ and $Y$ gives equality in the display. For $d=2$ the limiting ratio is then $11/4$, although $e(G)/n^2\to1/8$. Taking $d$ arbitrarily large before letting $t$ tend to infinity proves our assertion, since for fixed $d$ the limit of $e(H)/n^2$ is positive.

To see what is lost in counting pairs, call a path or walk \emph{short} if its length is at most three. For $x\in X$ the path $xy_i z_i$ is the only short $x,z_i$-path. Thus the same matching $\{y_i z_i:1\le i\le t\}$ occurs for every $x\in X$. In the second construction each clique edge is the middle edge of the unique short path between the corresponding leaves.

Wang, Zhang, and Zhu \cite[Lemmas~3--4]{WZZ} count distinct pairs of ends of critical subpaths. In Sections~\ref{temp} and~\ref{match} we also record the position of the edge on the path. Following an idea of Das and Fox \cite[Lemma~1.2]{DF}, we make use of matchings. In our case there is one matching for each vertex. Section~\ref{config} deals with the possible configurations of short paths. In Section~\ref{local} we show how a large common part of the matchings gives the required bound. In Section~\ref{last} we complete the proof by varying vertex multiplicities and applying the inequalities of Section~\ref{config}.

\section{Two-color templates}\label{temp}
For each edge $e$ of a diameter-three-critical graph $G$ of order $n$ there are vertices $u,w$ such that every short $u,w$-path contains $e$. We say that $u,w$ \emph{force} $e$. We shall color all but $o(n^2)$ edges red so that, for a suitable choice of $u,w$ for each red edge $e$, no other red edge occurs on any such path.

By a \emph{template} on $h\ge1$ vertices we mean two symmetric relations $R,L$, called red and blue, respectively, disjoint off the diagonal. Every vertex has a blue loop and may also have a red loop. Each step of a walk has a specified color and a loop has length one. An ordered pair $(u,w)$, possibly with $u=w$, is \emph{private} for $xy\in R$ if some short $u,w$-walk contains red and in every short $u,w$-walk containing red the only red step is $x\to y$, occurring once. Any such walk containing red is a \emph{witness} for $xy$. Its reverse is a witness for $yx$. A template is \emph{admissible} if every ordered red step has a private pair. Counting a red loop once and any other red edge twice, put
\[
 \lambda=\sup\{|R|/h^2:(R,L)\text{ is admissible}\}.
\]

\begin{lemma}\label{reduce}
$\limsup_{n\to\infty}M_3(n)/n^2\le\lambda/2$.
\end{lemma}
\begin{proof}
Let $G$ be a diameter-three-critical graph of order $n$. By \cite[Section~6.3, (13)--(14)]{LM}, we can color $o(n^2)$ edges blue and the others red so that every path of length two which is the unique shortest path between its ends contains a blue edge. We consider paths in $G$ throughout.

The red edges forced by their own ends form a matching, as in \cite[proof of Lemma~4]{WZZ}. Indeed, suppose that $xy,xz$ are two such edges. Neither $yz$ nor a common neighbor of $y,z$ different from $x$ can occur, since either gives a short $x,y$-path avoiding $xy$. This contradicts the choice of the coloring on $yxz$. Recolor these at most $n/2$ edges blue. For each remaining red edge choose one pair forcing it. The two vertices of this pair are nonadjacent.

If the chosen pair is at distance two, the shortest path is unique, since distinct paths of length two between the same vertices are edge-disjoint. Suppose that the forced edge is incident with neither vertex of the pair. It must be the middle edge of a shortest path of length three. Its direction is fixed by the distances from the first vertex, so the path is unique. Both subpaths of length two are then unique shortest paths and the two end edges are blue.

It remains to consider a red edge $xy$ forced by $x,w$. Every short $x,w$-path starts with $xy$. Let $xyzw$ be any such path of length three, even when $d(x,w)=2$. Then $xz$ is a nonedge and $y$ is the only common neighbor of $x,z$. Otherwise we could reach $z$ in at most two steps avoiding $xy$ and then go to $w$, since $xw$ is a nonedge. Consequently $yz$ is blue. We still have to deal with $zw$.

Take three copies of $V(G)$. Between the first and third copies put the ordered pairs $xw$ chosen in this case, between the second and third all edges $zw$ of $G$, and between the first and second all pairs $xz$ obtained above. Each $xz$ determines $y$. A triangle on $x,z,w'$ gives a path $xyzw'$ in $G$, since $x,w'$ are nonadjacent. Hence $xw'$ was chosen for $xy$, and so $w'=w$. Each $xz$ belongs to just one triangle. As there are at most $n^2$ triangles, the triangle removal lemma of Ruzsa and Szemer\'edi \cite{RS} (see also \cite{Fox}) gives $o(n^2)$ edges meeting them all. For each such $xz$ or $xw$ recolor $xy$ blue, and for each such $zw$ color $zw$ blue.

Thus every short path between the chosen ends of a remaining red edge contains just that red edge, in the prescribed direction. Add a blue loop at every vertex. On deleting loops from a short walk between distinct nonadjacent vertices we obtain a path, since any further repetition would leave a path of length at most one. The chosen pairs are therefore private, and $2e(G)\le\lambda n^2+o(n^2)$.
\end{proof}

\section{Pairs of vertices on a witness}\label{match}
Let $q\ge2$. Replace each vertex $x$ of an admissible template by $x_1,\ldots,x_q$. Join $x_i$ to $y_j$ in blue if $i=j$ and $xy\in L$, and in red if $i\ne j$ and $xy\in R$. The vertices with a common subscript form a \emph{layer}. A witness for $xy$ lifts to one for $x_i y_j$ by using subscript $i$ up to the red step and $j$ afterwards. Indeed, any competing short walk containing red projects to a walk with the prescribed single red step. The blue parts fix its subscripts, even when $x=y$. The resulting \emph{layered template} is admissible, has no red loops and has red density $(1-1/q)|R|/h^2$.

Choose one witness for each unordered red edge of the layered template and use the reverse for the opposite direction. By deleting closed subwalks on either side of the red step we may assume that both blue parts are simple. They lie in different layers. A single edge $xy$ cannot be a witness, since $xyxy$ would contradict privacy. Thus, up to reversal, we have the following three possibilities. In each case $xy$ is red. The witness \emph{occupies} the pairs having one vertex on either side of $xy$, including $x,y$ on their respective sides.
\begin{center}
\begin{tabular}{ccl}
\toprule Type&Walk&Occupied positions and directed labels\\\midrule
A&$xyz$&$xy:1,\ xz:3$\\
B&$xyzw$&$xy:5,\ xz:7,\ xw:9$\\
C&$zxyw$&$xy:11,\ xw:12,\ yz:12,\ zw:14$\\\bottomrule
\end{tabular}
\end{center}
Each listed position stands for an unordered pair, with the label shown in the indicated direction. The reverse-label involution interchanges the entries of $(1,2),\DThreeBreak(3,4),\DThreeBreak(5,6),\DThreeBreak(7,8),\DThreeBreak(9,10)$ and $(12,13)$. It fixes $11,14$ and the label $0$ of an unused position, called a hole. Diagonal positions are holes. We call a position \emph{near} or \emph{far} if it spans two or three steps of the witness, respectively.

The occupied pairs of a witness form a rectangle. Consider the subpath joining the vertices of any such pair, called its \emph{marked subwalk}. If we substitute for it a walk of at most the same length containing a red step, we still have a short walk between the original private ends. Consequently the substituted walk has the same single red step in the same direction.

It follows that distinct selected witnesses cannot occupy the same pair. Otherwise orient the two subpaths alike and substitute the shorter for the longer, allowing equality. The two witnesses have the same red edge, contrary to our choice. Thus all labels are well defined. Every blue edge is a hole since its ends are in one layer.

\begin{lemma}[A-position rule]\label{rule}
If $xu$ is an A position, $xv$ is occupied and $uv$ is a nonloop edge of either color, then $xu,xv$ are the two positions of the same A witness and $uv$ is blue.
\end{lemma}
\begin{proof}
Let $r,s$ be the lengths of the corresponding subpaths from $x$ to $u,v$, respectively. If $r<s$, replace the second subpath by the first followed by $uv$. If $r\ge s$, replace the first by the second followed by $vu$. In this case we may increase the length by one, but the first witness has length two. In either case privacy implies that $uv$ is blue and the two witnesses have the same red edge. They are therefore the same witness.
\end{proof}

We call the two positions of an A witness \emph{partners} and refer to Lemma~\ref{rule} as the A rule. Let $n$ be the order of the layered template and let $a,b,c$ be the numbers of its unordered red edges of types A, B, C, respectively, divided by $n^2$. The red density is $\rho=2(a+b+c)$. The disjointness of the rectangles gives $4a+6b+8c\le1$, whereas we need $8(a+b+c)\le1$.

For later use note that $c$ can tend to $1/8$ with $a=b=0$. On two vertices $x,z$ take a red loop at $x$, a blue edge $xz$ and both blue loops. The pair $(z,z)$ is private for $xx$. The $q$-layer construction gives $\binom q2$ red edges of type C on $2q$ vertices.

\section{Counting configurations}\label{config}

Put $B=2b$ and $C=2c$. We use the same letters for the corresponding limits. The example at the end of Section~\ref{match} shows that even if $\rho=2a+B+C$ tends to $1/4$, there need not be a single A witness. The situation changes if the limit exceeds $1/4$.

\begin{proposition}\label{coarse}
Let the number of layers tend to infinity and choose the witnesses as in Section~\ref{match}. Suppose that $a,b,c$ converge. If the limiting density $\rho$ is at least $1/4$, then either $(a,B,C)=(0,0,1/4)$ or
\[
                 20(\rho-1/4)+B+C<0.002.
\]
In the latter case $\rho<0.2501$ and $a>0.124$.
\end{proposition}

In particular, if $\rho>1/4$, the limiting proportion $2a/\rho=1-(B+C)/\rho$ of A witnesses exceeds $99.2\%$. We prove the proposition by counting small configurations in several ways, using products of frequencies as in the method of flag algebras \cite{Raz}. We require only necessary conditions. In particular, the lists below may include configurations which cannot occur. All terminating decimals are exact.

\subsection{Labels at a vertex}

Pass to a subsequence on which all the finitely many frequencies used below converge. A distinguished witness, called a \emph{root}, has weight $1/n^2$, once per unordered red edge. A free vertex has weight $1/n$. We choose free vertices in distinct layers outside the layers of the root, without changing the denominators. Excluding $d$ layers costs $d/q$ of each choice, so the error for a bounded number of choices is $O(1/q)$, uniformly in the root. We write $\E$ for limiting averages over independent uniform vertices and, when specified, over colorings.

Let $l(p,v)$ be the label from $p$ to $v$ and $\bar l$ the reverse of $l$. The following table gives the role $r(l)$ of $p$ for each label $l$.
\begin{center}\small
\begin{tabular}{cll@{\qquad}cll}
\toprule
$i$&Role&Labels&$i$&Role&Labels\\\midrule
0&hole&0&5&B head $y$&6\\
1&A source $x$&1,3&6&B vertex $z$&8\\
2&A head $y$&2&7&B terminal $w$&10\\
3&A terminal $z$&4&8&C vertex $x$ or $y$&11,12\\
4&B source $x$&5,7,9&9&C vertex $z$ or $w$&13,14\\\bottomrule
\end{tabular}
\end{center}
Let $\mathcal P_i$ be the displayed list of labels of role $i$, and $b_i=|\mathcal P_i|$. For each $l\in\mathcal P_i$ put
\[
 f_i(p)=n^{-1}\#\{v:l(p,v)=l\}.
\]
Indeed, each occurrence of $p$ in a nonzero role gives one entry of each listed label, and different witnesses occupy disjoint positions. Role 0 counts holes, including the diagonal. With $\boldsymbol b=(b_i)$ and $f(p)=(f_i(p))$ as columns, $\boldsymbol b^{\mathsf T}f(p)=1$. Counting the red steps from $p$ gives
\[
 H=\E f(p)f(p)^{\mathsf T}\succeq0,\qquad
 \boldsymbol b^{\mathsf T}H\boldsymbol b=1,\qquad
 \rho=\sum_{i\in\{1,2,4,5,8\}}(H\boldsymbol b)_i.
\]

\subsection{A witness and an external vertex}\label{one}

Let $v$ lie outside the two layers of a root. Record the type of the root and the labels to $v$ from $x,y,z,w$ in this order, using zero for the last entry for A. For C fix either orientation at each root. The simultaneous interchange of $x,y$ and $z,w$ preserves the labels on the rectangle. We divide the counts by $n^3$.

We describe a simple observation used in both enumerations. In an actual configuration group the observed nonzero positions according to their selected witnesses. Include these witnesses and the roots, each just once. Keep the prescribed identifications of observed vertices, but give each remaining vertex occurrence in each witness a separate copy. Retain the steps of these walks and all blue loops.

Identifying the copies gives a color-preserving projection onto the original walks. It is one-to-one on the selected red edges, and their ends remain distinct, even for edges arising from red loops before layering. Hence a competing walk with two red steps, a wrong red edge or a reversed red step would project to a walk with the same defect. Thus splitting preserves privacy. This also holds for any subcollection of the witnesses.

The enumeration in \file{flags.cpp} starts with the first unassigned position. We may leave a hole there or put a witness through it. Try all types and all roles for $v$, using the symmetry of C to place $v$ at $x$ or $z$ in that case. No other vertex on the side of $v$ can be a root vertex, since $v$ lies in a third layer. On the opposite side try all partial injections into the available root vertices and use new vertices elsewhere. Assign all positions from the identified vertices to $v$ together.

To see that the list is complete, follow the groups of an actual configuration. When an occupied position is reached, no position of its group has been assigned, since the whole group would have been assigned at the same time. One choice gives just the required identifications. Induction and the preceding projection prove the assertion. Each new witness adds at most two vertices, giving at most $5+2\cdot4=13$ vertices altogether. For A, B and C the lists have $291$, $1787$ and $1829$ entries, respectively.

The routine \file{valid} in \file{common.h} tests walks of length three. Blue loops extend any shorter walk to this length. The words $RRR,RRL,RLR,LRR$ are forbidden, and $RR$ is also tested directly. For $RLL,LLR,LRL$ the red step must be $x\to y$. In particular, for $LRL$ every red step from a blue neighbor of the first end to a blue neighbor of the last must have tail $x$ and head $y$. The prescribed walk is present by construction.

For $l\ne0$, let $T(l,u,v)$ denote the limiting frequency of the labels $l,u,v$ on $12,13,23$ of an ordered triple. Since $12$ determines its witness, we obtain $T$ by summing the above frequencies over both orders of each occupied position of the root, even for labels 11 and 14. Then
\[
 \sum_v T(l,u,v)=H_{r(l),r(u)},\qquad
 T(l,u,v)=T(u,l,\bar v)\quad(u\ne0),
 \quad \sum_{l\ne0}T(l,0,0)\le H_{00}.
\]
For the first identity fix vertex 1 and choose 2 and 3 independently. Excluding the root layers costs $O(1/q)$. The second identity interchanges 2 and 3. For the inequality fix 3 and drop the condition that $12$ be occupied.

\subsection{Two witnesses at one vertex}\label{joint}

Suppose that $p$ has roles $i,j\in\{1,4,8,9\}$ in two witnesses. For either role the first label in its list determines the witness once its other end is given. Thus at most $n/q$ witnesses have a given opposite layer. We omit pairs with the same opposite layer, at a cost of at most $nq(n/q)^2=n^3/q$ choices for fixed roles.

List the opposite vertices in the order of $\mathcal P_i$ and $\mathcal P_j$. For C, when $p=x,y,z,w$ these lists are $(y,w),(x,z),(y,w),(x,z)$, respectively. Let $A$ be the matrix of directed labels from the first list to the second, and put $A^*_{st}=\overline{A_{ts}}$. Count each unordered pair of witnesses at $p$ once, divided by $n^3$, taking $i\le j$. Interchanging the roots replaces $A$ by $A^*$. When $i=j$ use the lexicographically larger of their tuples of columns. The variable of this representative counts the unordered pair just once, even when $A=A^*$.

Fix $i$, a label $t\in\mathcal P_j$ at $p$ and a column $c$ of length $b_i$. Count occurrences of role $i$ with $l(p,v)=t$ and column $c$ from the opposite list to $v$. Summing over the unused entries gives a sum of single-root frequencies. On the other hand, $pv$ determines the second witness and the place of $v$ in its list. Thus the same sum is obtained by taking the two-root frequencies with multiplicity equal to the number of orders giving $i,t,c$. These equations (\file{cons}) count both $A$ and $A^*$, twice when $i=j$ and $A=A^*$.

We form the matrices from the available columns and apply the same test to $A^*$. By the double count every genuine matrix occurs. For the joint test in \file{joint.cpp} identify the two copies of $p$ and split any other common vertex on its side. A witness accounting for a nonzero cell joins the two opposite layers. Its red edge is therefore distinct from both root edges.

The label of the first uncovered nonzero cell gives the type of its witness. Try every pair of places with this label, using the C symmetry as before. Extend both identifications by partial injections into the corresponding lists, using new vertices elsewhere. All cells between identified vertices must be uncovered and have the prescribed labels. Remove them together. As above, this procedure follows the groups of any actual matrix. A violation of privacy persists on adding walks, so we can stop that branch. The zero matrix is retained without a further test. The two roots and at most nine additional witnesses use at most $7+2\cdot9=25$ vertices, within the 32-bit sets of \file{common.h}. Of the $76\,797$ candidates for $i\le j$, symmetry leaves $43\,951$, of which $39\,321$ pass the joint test.

\subsection{Two colorings of the pairs of four vertices}

We now replace labels by colors in two ways. The first preserves the directions of the A positions, the second those of the three B positions.
\begin{center}\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{c*{15}{c}}
\toprule
Label&0&1&2&3&4&5&6&7&8&9&10&11&12&13&14\\\midrule
Eight&0&1&2&3&4&5&5&6&6&7&7&5&6&6&7\\
Nine&0&4&4&5&5&1&2&3&6&7&8&$\{1,2\}$&3&6&$\{7,8\}$\\\bottomrule
\end{tabular}
\end{center}
For each unordered position labeled 11 or 14 assign the indicated two colors to its two directions in random order, independently and with equal probabilities. In the first coloring reversal interchanges $1,2$ and $3,4$, and in the second $1,2$, $3,6$ and $7,8$. Other colors are fixed. Write $\bar t$ for the reverse of $t$.

For four vertices in distinct layers read the colors in the order $(12,\DThreeBreak 13,\DThreeBreak 23,\DThreeBreak 14,\DThreeBreak 24,\DThreeBreak 34)$. Denote by $P_k(\omega)$ the limiting frequency of the word $\omega$, with denominator $n^4$, averaging over the choices when $k=9$. On each triangular face we allow the zero triple and all permutations and recolorings of the triples obtained in Section~\ref{one}. Indeed, any nonzero position can be taken first and determines its root. We extend each possible first face to a fourth vertex subject to the same test on the other three faces.

The colors of red edges are $R_8=\{1,2,5\}$ and $R_9=\{1,2,4\}$. Those in $F_8=\{3,4,7\}$ and $F_9=\{5,7,8\}$ occur only on the near pair of A or a far pair of B or C. Such a pair is private, so if $12$ has color in $F_k$, neither $1342$ nor $1432$ can be entirely red. Apply this test in every order.

Permuting the vertices, reversing colors where necessary, preserves frequency. Let $x_O$ be the frequency of one word in the orbit $O$. Thus $\sum_O|O|x_O=1$, and in any marginal we count the distinct words of $O$ satisfying its conditions. The two lists have $33\,230$ and $102\,560$ words in $1623$ and $4560$ orbits, respectively. When the first color is nonzero, summing over the last three colors gives the recoloring of $T$. Multiplication by eight clears the three possible factors $1/2$.

Let $p_i$ be the frequency of color $i$ on $12$ and $D_{ij}$ the joint frequency of $i,j$ on $12,34$. In an actual limit $D_{ij}=p_i p_j$, since we can choose the pairs independently up to the vanishing layer error and the color choices are independent. In particular $D\succeq0$. Counting both directions gives
\[
\begin{array}{ll}
8:&p_1=p_2=p_3=p_4=a,\quad p_5=p_7=2(b+c),\quad p_6=2b+4c,\\
9:&p_1=p_2=p_7=p_8=b+c,\quad p_3=p_6=b+2c,\quad p_4=p_5=2a.
\end{array}
\]
For colors $j,j'$ of equal frequency as displayed, impose $D_{ij}=D_{ij'}$ for every $i$. In both palettes $p_0=1-4a-3B-4C$. We distinguish palettes by superscripts $(k)$ or subscripts $k$ when necessary.

For eight colors, fix the colors on $12,13,23$ and sum over the fourth vertex. The totals for color 1 and color 3 on $14$ coincide. This follows by fixing the actual triangle, since these two labels have the same count in every row and the excluded layers cost $O(1/q)$.

For each color $i$ define a matrix of order $k^2$ by
\[
 Q^{(k)}_i[(j,l),(m,s)]=\sum_t P_k(i,j,l,m,s,t).
\]
Fix the coloring and a pair $12$ of color $i$. Form the vector counting third vertices according to their colors on $13,23$ and divide by $n$. Its outer product counts two choices of such a vertex. Summing with weight $n^{-2}$ over $12$ and averaging over colorings gives $Q^{(k)}_i$ in the limit, since excluding coincident external layers costs $O(1/q)$. Thus $Q^{(k)}_i\succeq0$, even if $p_i=0$.

Project the eight colors by $(0,4,4,5,5,1,2,3)$ and the nine by $(0,\DThreeBreak 1,\DThreeBreak 1,\DThreeBreak 2,\DThreeBreak 4,\DThreeBreak 5,\DThreeBreak 2,\DThreeBreak 3,\DThreeBreak 3)$, in order starting at zero. The resulting color of every directed label is the same in both palettes for every random choice. Equate the two sums for each projected word, using one representative per permutation orbit.

There is a further relation between two witnesses of type B.
Take a B root $xr_0r_1r_2$ and an external vertex $v$. Suppose the labels on $r_jv,r_kv$ are $6+2j,6+2k$, where $0\le j<k\le2$. They identify two B prefixes from $v$. Follow the first to $r_j$, traverse the blue chain of the root to $r_k$ and append the remaining blue suffix of the second witness. The total length is $(1+j)+(k-j)+(2-k)=3$. This walk joins the private pair of the second witness and contains only the red step of the first. Privacy forces the same ordered red step. Both prefixes therefore belong to a single selected witness.

Interchanging that witness and the root, with $x$ as the new external vertex, preserves the two specified positions and reverses the label on $xv$. The sources lie in distinct layers outside the common chain layer. Hence the exchange is an involution on the counted configurations. After summing out the unspecified position of the chain we obtain 18 equations, one for each choice of $j,k$ and each of the six pairs of distinct reverse labels.

\subsection{Products of the frequencies at vertices}

To compare the two colorings with the original labels put
\[
 W_{lij}=\E[\ind_{l(x,y)=l} f_i(x)f_j(y)],\qquad
 Z_{ijk}=\E[f_i(x)f_j(x)f_k(x)] .
\]
Exchanging $x,y$ gives $W_{lij}=W_{\bar lji}$, and $Z$ is symmetric in all three indices. These symmetries leave 765 and 220 variables. We have
\[
 \sum_j b_j W_{lij}=H_{r(l),i},\qquad
 \sum_k b_k Z_{ijk}=H_{ij},\qquad
 \sum_l W_{lij}=\E f_i\,\E f_j .
\]
The first two identities use $\boldsymbol b^{\mathsf T}f=1$, and in the first we then sum over $y$ at fixed $x$. The last uses independence of $x,y$. For the four groups of roles belonging to holes, A, B and C, the means are respectively
\[
 (p_0,a,b,2c)=(p_0,p_4/2,2p_1-p_3,2(p_3-p_1))
\]
in the nine-color notation. For instance a C witness contributes twice to each of roles 8 and 9. Introduce the ten products of two group means, including squares, as nonnegative variables. For each such variable, equate it to the expanded product on the right with $p_i p_j$ replaced by $D_{ij}$. Multiply both sides by four to clear denominators.

To relate these moments to the four-point marginals, let $s_{\alpha,l}$ be the probability that label $l$ receives color $\alpha$, and set $M_{\alpha,i}=\sum_{l\in\mathcal P_i}s_{\alpha,l}$. At a fixed vertex $x$ a fresh position in its row has color $\alpha$ with probability $\sum_iM_{\alpha,i}f_i(x)$ before layer exclusions. Thus the probabilities of colors $(\alpha,\beta,\gamma)$ on $(12,13,24)$ and $(12,13,14)$ are respectively
\[
 \sum_{l,i,j}s_{\alpha,l}M_{\beta,i}M_{\gamma,j}W_{lij},
 \qquad
 \sum_{i,j,k}M_{\alpha,i}M_{\beta,j}M_{\gamma,k}Z_{ijk}.
\]
For the first, fix vertices 1 and 2 and sample 3 and 4 independently. For the second, fix only vertex 1. Direction choices are independent on the three distinct positions, and the layer errors vanish. Equating these expressions to the corresponding four-point marginals and multiplying by eight gives integer equations. Finally, for each $l$,
\[
 \begin{pmatrix}
 Z_{r(l),\cdot,\cdot}&W_{l,\cdot,\cdot}\\
 W_{\bar l,\cdot,\cdot}&Z_{r(\bar l),\cdot,\cdot}
 \end{pmatrix}\succeq0 .
\]
Indeed this is $\E[\ind_{l(x,y)=l}\xi\xi^{\mathsf T}]$ for the column $\xi$ obtained by stacking $f(x)$ above $f(y)$.

\subsection{Two external vertices at an A witness}\label{gamma}

Fix a selected A witness $xyz$. With $L_8$ denoting the eight-color map on directed positions, put
\[
 d(v)=(L_8(x,v),L_8(y,v),L_8(z,v)),\qquad t=L_8(v,w).
\]
These definitions make sense for all $v,w$. When counting the ordered pattern $(d(v),d(w),t)$ we require $x,\{y,z\},v,w$ to lie in four different layers. Let $\Gamma(d,d',t)$ be the limiting count over roots and ordered external vertices divided by $n^4$. Its sum over ordered patterns is $a$. Each variable is the frequency of one ordered pattern. Interchanging $v,w$ gives $\Gamma(d,d',t)=\Gamma(d',d,\bar t)$.

Each of $d,d'$ occurs in the eight-color image of the single-root list for A, which contains 54 triples. For $i=1,2$ define
\[
 \pi_i(d,d',t)=(2i-1,d_1,d_{i+1},d'_1,d'_{i+1},t).
\]
These are precisely the four-point words on $(x,y,v,w)$ and $(x,z,v,w)$, respectively, so both must be allowed. If $t\in F_8$, at most one edge of each of $\{vy,zw\}$ and $\{vz,yw\}$ can be red, since the blue edge $yz$ would give a competing red-blue-red walk. Testing these conditions on all $54^2\cdot8$ choices leaves $14\,168$ ordered patterns. The external interchange has 160 fixed points, giving $7164$ variables.

Summing over $d',t$ recovers the single-external-vertex frequency for $d$. For each allowed word $\omega$ starting with $2i-1$ we have
\[
 \sum_{\pi_i(d,d',t)=\omega}\Gamma(d,d',t)=P_8(\omega).
\]
Indeed, color 1 or 3 on the first pair determines the A witness. The omitted vertex lies in the layer of the second vertex, so the layer restrictions agree and the completion is unique. For fixed $d$ put $r=(d'_1,d'_2,d'_3,t)$. The equations
\[
 \sum_{d',t}\Gamma(d,d',t)(\ind_{r_i=1}-\ind_{r_i=3})=0
 \qquad(1\le i\le4)
\]
follow from the equality of the counts of colors 1 and 3 toward $w$ from $x,y,z,v$, respectively, with the root and $v$ fixed. Sum once per distinct ordered pattern, taking absent terms to be zero.

Finally, form the vector whose entry at $d$ counts external vertices of pattern $d$ at the fixed root, divided by $n$. Sum its outer products over roots with weight $n^{-2}$. Excluding coincidences of the two external layers costs $O(1/q)$, so
\[
 \left(\sum_t\Gamma(d,d',t)\right)_{d,d'}\succeq0 .
\]

\subsection{Six integer certificates}\label{products}
For an earlier use of rational certificates in flag algebra calculations, see Pikhurko and Vaughan \cite[Section~3.1]{PV}. Let $X\ge0$ be the frequency vector, with equations $EX=e$ and ordinary inequalities $GX\le0$. Only the normalizations of $H$ and the two four-point distributions have nonzero right sides, all equal to one. For the first five tests $G$ contains only the hole inequality of Section~\ref{one}. The six regions in Table~\ref{regions} are restricted to
\[
 \begin{aligned}
 K&=\{x=(a,B,C)\ge0:4a+3B+4C\le1,\ \rho=2a+B+C\ge1/4\},\\
 \Phi&=20(\rho-1/4)+B+C .
 \end{aligned}
\]
The packing bound follows from $p_0\ge0$. The first three tests omit $\Gamma$, the next two include it, and \file{g} adds rows from Section~\ref{last} for a maximizing sequence with $\lambda>1/4$. The respective counts of columns, equations and ordinary inequalities are
\[
 (50\,461,5143,1),\qquad (57\,625,8406,1),\qquad (57\,625,8538,1214).
\]
We omit symmetric duplicates, such as those from permuting the leaves of a star, and keep 41 zero equations per system to preserve indices. Put $U_s=0$ for the first five tests and $U_{\file{g}}=U_1+14U_2$ as defined before \eqref{eq:8}.

For each row $s$ of Table~\ref{regions} the corresponding JSON file supplies a positive integer $S$, integer vectors $y,z,r$ with $z\le0$, integer matrices $A_8,A_9$, and a list of triples $(w,M,u)$ with $w$ a positive integer, $M$ one of the positive semidefinite matrices above and $u$ an integer vector of the matching dimension. Write $\langle A,D\rangle=\sum_{ij}A_{ij}D_{ij}$. Form the linear function
\[
 \mathcal L(X)=y^{\mathsf T}EX+z^{\mathsf T}GX+r^{\mathsf T}H\boldsymbol b+
 \sum_{k=8,9}\langle A_k,D_k\rangle+\sum_{(w,M,u)}w u^{\mathsf T}Mu .
\]
The first check is that \emph{every coefficient of $-S U_s-\mathcal L$ is nonnegative}. Hence $\mathcal L(X)\le-SU_s(X)$ for $X\ge0$. On actual limiting frequencies $z^{\mathsf T}GX$ and the square terms are nonnegative. Substituting $EX=e$, $H\boldsymbol b=\E f=(p_0,a,a,a,b,b,b,b,C,C)^{\mathsf T}=:\mu$ and the exact products $D_k=p^{(k)}(p^{(k)})^{\mathsf T}$ gives
\[
 q_s(x):=\frac{y^{\mathsf T}e+r^{\mathsf T}\mu+
\sum_{k=8,9}(p^{(k)})^{\mathsf T} A_k p^{(k)}}{S}
 \ \le\ \frac{\mathcal L(X)}{S}\ \le\ -U_s(X).
\]
Exactness of the products permits arbitrary signs in $A_k$. Thus $q_s$ is a polynomial of degree at most two in three variables.

\begin{table}[tb]
\centering\small
\caption{Tests on $K$. Pairs include repetitions. The last column bounds $10^6$ times each positive polar entry from below. The only zero is the diagonal at $(0,0,1/4)$ in \file{c}.}\label{regions}
\begin{tabular}{clrrrr}
\toprule
File&Additional conditions&Vertices&Pairs&Zeros&Bound\\\midrule
\file{b}&$a\le0.02,\ C\le0.16$&8&36&0&57\\
\file{c}&$a\le0.02,\ C\ge0.16$&7&28&1&4500\\
\file{m}&$0.02\le a\le0.10$&8&36&0&162\\
\file{h1}&$0.10\le a\le0.116$&8&36&0&605\\
\file{t1}&$a\ge0.116,\ \Phi\ge0.002$&8&36&0&51\\
\file{g}&$a\ge0.116,\ \Phi\le0.002$&4&10&0&302\\
\bottomrule
\end{tabular}
\end{table}

For the second check put $Q_s=q_s$ except for $Q_{\file{g}}=q_{\file{g}}+0.016a$. Write $t(x)=(1,a,B,C)^{\mathsf T}$ and $Q_s(x)=t(x)^{\mathsf T}M_s t(x)$ with $M_s$ symmetric. Evaluating the homogenized form on unit vectors and their pairwise sums determines $M_s$ by polarization.

Take all feasible intersections of triples of independent boundary planes of the indicated region. They give its vertices, since a point at which the active normals fail to span admits small perturbations in both directions orthogonal to them. Conversely three independent tight equations fix a point. Let $V_s$ have columns $t(v)$ for these vertices $v$. The second check is entrywise nonnegativity of $V_s^{\mathsf T}M_s V_s$. Indeed the region is a bounded polytope, so $t(x)=V_s\alpha$ for some $\alpha\ge0$ with $\sum_i\alpha_i=1$. Hence $Q_s(x)$ is a weighted average of the entries with weights $\alpha_i\alpha_j$. Testing just the diagonal would not suffice.

Run \file{sh verify.sh} in the supplement. The script \file{generate.py} constructs the rows and matrices, and \file{check.py} checks all $324\,258$ column coefficients of $-S U_s-\mathcal L$ over the integers and all $182$ upper-triangular polar entries over the rationals. No optimization software is required.

\begin{proof}[Proof of Proposition~\ref{coarse}]
The first five regions cover all points of $K$ with $\Phi\ge0.002$. In any of them $Q_s=q_s\le0$ on actual limits. All polar entries are nonnegative. Thus each diagonal term $\alpha_i^2(V_s^{\mathsf T}M_sV_s)_{ii}$ vanishes. The only possible vertex of positive weight is $(0,0,1/4)$ in \file{c}. Otherwise $\Phi<0.002$, giving $\rho<0.2501$ and $2a=\rho-B-C>0.248$, as required.
\end{proof}

\section{Local stability}\label{local}
We return to a single layered template with vertex set $V$ of order $n$. If $xyz$ is a selected A witness, we say that $x$ \emph{uses} the pair $Q=\{y,z\}$, with head $y$ and terminal $z$. We call $Q$ a \emph{target pair}. A vertex \emph{contacts} $Q$ if it has a red neighbor in $Q$. The incidence $(x,Q)$ is \emph{missing} if $x$ does not use $Q$. We exclude loops from adjacency and write $z_+=\max\{z,0\}$. In a product of disjoint vertex sets we refer to the position $xv$ in row $x$ and column $v$ as a cell.

The following lemma concerns a set of vertices using nearly the same matching. Its last hypothesis takes account both of vertices outside the two sets and of missing incidences between them.

\begin{lemma}[Local stability]\label{stability}
Let $S_0$ be a matching of target pairs and $X_0\subseteq V\setminus V(S_0)$. Put $s_0=|S_0|/n$, $k_0=|X_0|/n$ and let $g_0$ count missing incidences in $X_0\times S_0$ divided by $n^2$. Then
\begin{equation}
 s_0\le0.2501,\quad k_0\le0.5002,\quad 1-k_0-2s_0+14g_0\le0.016
 \quad\Longrightarrow\quad |R|\le n^2/4. \label{eq:1}
\end{equation}
\end{lemma}

\subsection{Users and target pairs}\label{users}
The pairs used by $x$ form a matching, since two pairs through $v$ would give two witnesses occupying $xv$. Suppose that $x,x'$ use the same pair and $y$ is the head for $x'$. Then $xx'$ is a hole by the A rule in row $x$ along the red edge $yx'$. Nor can $xx'$ be blue, by the A rule in row $y$ applied to $yx,yx'$, which belong to different witnesses. Consequently for any selected A witness $xyz$ the users of $\{y,z\}$ are disjoint from the ends of the matching used by $x$.

Let $Q=\{y,y'\}$ be a target pair. No walk of length two from $y$ to $y'$ contains red, since substituting it for the blue step in an A witness would contradict privacy. Hence a vertex $v$ has at most one red neighbor in $Q$. If $vy$ is red and $vy'$ is occupied, its marked subwalk has length at least two. Substituting $vyy'$ shows that $vy'$ belongs to the witness of $vy$. We call this the target pair property.

Let $x$ use two distinct pairs. By the A rule in row $x$ no edge joins these pairs. Moreover, if a cell $uv$ between them is occupied, then both $u$ and $v$ are terminals for $x$. Indeed, if $xu$ were red, the A rule in row $v$ along $xu$ would give a contradiction. The same holds for $xv$.

Assume now the hypotheses of \eqref{eq:1}. We choose $X\subseteq X_0$ and a matching $S$, possibly containing pairs outside $S_0$, so that any three pairs in $S$ have a common user in $X$. Put $\alpha=1-k_0-2s_0\ge0$. Then $14g_0\le0.016$ and $s_0\ge(1-0.5002-0.016)/2=0.2419$. Let $X$ consist of the vertices of $X_0$ using at least $0.704|S_0|$ pairs of $S_0$. Put $r=|X|$, $k=r/n$ and $\delta_X=k_0-k$. Each deleted row misses at least $0.296s_0n>n/14$ pairs. Hence $k\ge k_0-14g_0\ge1-2s_0-0.016\ge0.4838$. Any two rows of $X$ share a pair, so no position within $X$ is occupied or blue.

Take for $S$ all target pairs used by more than $2r/3$ vertices of $X$. Any three or fewer have a common user since fewer than $r$ vertices miss at least one of them. By the preceding observations $S$ is a matching, $Y=V(S)$ is disjoint from $X$, and the only edges in $Y$ are the blue pairs of $S$. Put
\[
 S_1=S\cap S_0,\quad M=V\setminus(X\cup Y),\quad
 m=|M|/r,\quad s=|S|/r,\quad u=|V\setminus(X\cup V(S_1))|/r.
\]
Let $r^2g$ be the number of missing incidences in $X\times S_1$ and put $\delta_S=|S_0\setminus S_1|/n$. Count separately the misses in deleted rows, those in $X$ at pairs of $S_0\setminus S_1$ (at least $r/3$ per pair), and those in $X\times S_1$. Thus
\[
 g_0\ge0.296s_0\delta_X+(k/3)\delta_S+k^2g,\qquad
 ku=\alpha+\delta_X+2\delta_S .
\]
Since $14k/3>2$, we get $ku+14k^2g\le\alpha+14g_0\le0.016$. Hence $\delta_S\le3(0.016)/(14k)<0.0071$ and $|S\setminus S_1|\le ru/2\le0.008n$. Thus $(0.2419-0.0071)/0.5002\le s\le(1-k)/(2k)$, and every retained row uses at least a fraction $(0.704s_0-0.0071)/(s_0+0.008)>0.652$ of $S$, the ratio increasing in $s_0$. In particular
\begin{equation}
 k\ge0.4838,\quad 0.469\le s\le0.534,\quad m\le u,\quad
 u+6.77g\le0.016/0.4838<0.0331 . \label{eq:2}
\end{equation}

In this section a star on a sum denotes division by $r$, and $e(A),e(A,B)$ count unordered red edges in $A$ or between disjoint $A,B$, divided by $r^2$. For $v\in M$ put $d_v=r e(\{v\},Y)\le s$. Let $P=\{v\in M:d_v>0.68s\}$, $L=M\setminus P$, $p=|P|/r$ and $l=|L|/r$. Here $L$ denotes a vertex set.

If $x\in X$ uses a pair of $S$ contacted by $v\in M$ at $y$, then $xv$ is a hole by the A rule in row $x$ along $yv$. Nor is $xv$ blue, by the A rule in row $y$ at $yx,yv$ from distinct witnesses. This applies to every $(x,v)\in X\times P$ since $0.652+0.68>1$. Partition $L$ into $L_0$ with no occupied cell to $X$ and $L_1$ with at least one. For $v\in L_1$ a row occupied at $v$ therefore uses no pair of $S$ contacted by $v$, giving $d_v\le0.348s$.

Split $L_1$ into $L_{\mathrm s}$ with at most $r/3$ occupied cells to $X$ and $L_{\mathrm h}$ with more. Write $l_i=|L_i|/r$ for all four subscripts. Any neighbor of $y\in Y$ in $M$, in either color, has a hole to every user in $X$ of the pair containing $y$, by the A rule in the user's row. As there are more than $2r/3$ such users, $L_{\mathrm h}$ has no adjacency to $Y$.

\subsection{Red edges leaving the users}
\begin{lemma}[Weighted incidences]\label{weightedincidence}
On a finite simple graph with vertex set $W$, assign symmetric weights $0<w_{ij}=w_{ji}\le2/3$ to the edges and set $w_{ij}=0$ elsewhere. If $q_i=\sum_jw_{ij}\le1$ and $q_i+q_j-w_{ij}\le1$ on edges, then $\sum_iq_i\le2|W|/3$.
\end{lemma}
\begin{proof}
We distribute the excess over $2/3$ at each vertex among its neighbors. Put $a_i=(q_i-2/3)_+$, $b_i=(2/3-q_i)_+$ and $t_{ij}=\min\{a_i,w_{ij},b_j\}$. It suffices to show that $\sum_jt_{ij}\ge a_i$ and $\sum_i t_{ij}\le b_j$.

Suppose $a_i>0$. If two incident weights $w_{ij},w_{ik}$ exceed $1/3$, both exceed $a_i$. Adding the two edge inequalities gives $q_j+q_k\le2-2q_i+w_{ij}+w_{ik}\le2-q_i$, so $b_j+b_k\ge4/3-q_j-q_k\ge a_i$. Otherwise the incident weights at most $1/3$ sum to at least $q_i-2/3=a_i$. On each such edge $q_j\le4/3-q_i$, so $b_j\ge a_i$. In either case the sum of the truncated weights $t_{ij}$ is at least $a_i$, proving the first bound.

If $q_j\le1/3$, then $\sum_i t_{ij}\le q_j\le b_j$. Otherwise put $I=\{i:t_{ij}>0\}$. The claim is immediate for $|I|\le1$. If $|I|\ge2$, then $q_j<2/3$ and the edge inequalities give
\[
 \sum_i t_{ij}\le\sum_{i\in I} a_i
 \le\sum_{i\in I}w_{ij}-|I|(q_j-1/3)\le 2/3-q_j=b_j .
\]
Summing the two bounds gives $\sum_i a_i\le\sum_i b_i$, as required.
\end{proof}

We shall count the red edges from $X$ and those within $P$ separately. Let $r^2J$ count the cells of $X\times Y$ occupied by witnesses of red edges between $P$ and $Y$. The same quantity occurs with opposite effects in \eqref{eq:3} and \eqref{eq:5}. Put
\[
 D=2s+l-2e(X,Y\cup L),\qquad
 h=\tfrac12\big(u-p+\sqrt{(u-p)^2+8g}\big),\qquad \beta=(1-8h)/9 .
\]
\begin{lemma}[Edges from the users]\label{localcross}
We have
\begin{align}
 D&\ge l_0+\beta l_1+\tfrac{2(2-h)}9 l_{\mathrm s}+\tfrac23 J, \label{eq:3}\\
 \beta&\ge m+1.34p . \label{eq:4}
\end{align}
\end{lemma}
\begin{proof}
For $i,j\in L_1$ let $w_{ij}$ be the fraction of $X$ using $\{i,j\}$, with $w_{ii}=0$. Write $A_i$ for rows using such a pair at $i$. Each row uses a matching, so $q_i=\sum_jw_{ij}=|A_i|/r\le1$. Also $w_{ij}\le2/3$ since $\{i,j\}\notin S$. If $w_{ij}>0$, then $ij$ is blue, so the A rule forces rows in $A_i\cap A_j$ to use $i,j$ together. Thus $q_i+q_j-w_{ij}=|A_i\cup A_j|/r\le1$. Lemma~\ref{weightedincidence} gives $F=\sum_{i\in L_1}^*(1-q_i)\ge l_1/3$.

Consider the array $X\times(Y\cup L_1)$. In each row reserve both cells of every pair of $S$ contacted by this row. Also reserve both cells of every A witness from the row to a pair in $L_1$. Each reservation contains one red cell. By the target pair property the other cell is either a hole or belongs to the same witness. In $L_1$ both are occupied. Let $r^2K$ count the noncontacts in $X\times S$.

The two kinds of reservations use $2r^2(s-K)$ and $r^2(l_1-F)$ cells, leaving $r^2(F+2K)$ available. Every remaining red edge from $X$ goes to $L_1$, since there is none to $X\cup P\cup L_0$ and all contacts in $Y$ are reserved. Let $r^2N$ count those with an A or B witness starting in $X$, and $r^2H$ the others. Here $H$ is a number. We have $e(X,Y)=s-K$ and $e(X,L)=(l_1-F)/2+N+H$, whence
\[
 D=l_0+F+2K-2N-2H .
\]

We assign three available cells to each $xv$ counted by $N$. Its witness occupies no reserved cell by the preceding observation. All its positions lie in row $x$ outside the columns of $X\cup P\cup L_0$. For B take all three positions. For A write the witness as $xvt$. Then $t\in Y$, since $t\in L_1$ would give a reservation. Let $t'$ be its mate in $S$. Since $xt$ already has partner $xv$, the A rule along $tt'$ makes $xt'$ a hole. Neither $xt$ nor $xt'$ is red, so the pair is uncontacted. Take $xv,xt,xt'$. The hole $xt'$ determines $xt$ and hence the witness, so no cell is assigned twice. The $r^2J$ cells are still available, since all occupied cells used so far belong to witnesses of red edges meeting $X$.

For $v\in L_1$ let $X_v$ consist of the rows $x$ with $xv$ counted by $H$. Put $H_v=|X_v|/r$, so $H=\sum_{v\in L_1}^*H_v$. Each such witness contains $vxt$ with $xt$ blue, being A or B starting at $v$, or C read toward $x$. For fixed $v$ the vertices $t$ are distinct since $vt$ determines the witness. As $xt$ is a nonloop blue edge, $t\notin X\cup P$. At most $r(u-p)$ of these vertices lie outside $V(S_1)$. For $t\in V(S_1)$ no $x'\in X_v$ uses its pair, by the A rule in row $t$ along the red edge $x'v$. Thus every row of $X_v$ misses the same set of at least $(|X_v|-r(u-p))_+/2$ pairs. Consequently
\[
 2r^2g\ge |X_v|\max\{0,|X_v|-r(u-p)\},\qquad H_v\le h .
\]
Here we use $g$ separately for each $v$ and do not sum the resulting bounds on the numbers of missing incidences.

For each $xv$ counted by $H$, count its red cell and charge $w_{vj}$ to each $xj$ with $w_{vj}>0$. By the target pair property of $\{v,j\}$, $xj$ is nonred and, if occupied, belongs to the witness of $xv$. Thus the charge avoids reservations, counted red cells and occupied cells counted by $N$ or $J$. The extra holes for $N$ lie in $Y$. Different $v$ may charge $xj$, but the total there is at most $\sum_v w_{vj}=q_j\le1$. The total load from $xv$ is $1+q_v$, including its own red cell. Column $j$ receives additional charges of total weight at most
$\sum_v|X_v|w_{vj}\le rhq_j$.
If $j\in L_{\mathrm s}$ then $q_j\le1/3$ by occupancy of the rows in $A_j$. At least $2r/3$ cells in this column are holes, all available since reservations in $L_1$ are occupied. Even if all charges fall on holes, their unused capacity is at least $2r/3-rhq_j\ge r(2-h)/3$. These holes cannot be among the extra holes charged to $N$, which are all in $Y$. Thus at least $r^2 Z$ units of the available capacity remain unused, where $Z=(2-h)l_{\mathrm s}/3$. Summing and dividing by $r^2$ gives
\[
 3N+H+\sum_{v\in L_1}^*q_vH_v+J+Z\le F+2K .
\]
Eliminating $N$ and using $H_v\le h$ and $\sum_{v\in L_1}^*(2-q_v)=l_1+F$ gives
\[
 \begin{aligned}
 3(D-l_0)&\ge F+2K-2\sum_{v\in L_1}^*(2-q_v)H_v+2J+2Z\\
 &\ge(1-2h)F+2K-2hl_1+2J+2Z.
 \end{aligned}
\]
By \eqref{eq:2}, $h\le u-p+\sqrt{2g}\le0.0331+\sqrt{2(0.0331)/6.77}<0.133$. Thus $1-2h>0$, so substituting $F\ge l_1/3$ proves \eqref{eq:3}. For \eqref{eq:4}, the coefficient of $p$ after using $h\le u-p+\sqrt{2g}$ is $1.34-8/9>0$. Use $p\le m\le u$, $1.258^2>2(8/9)^2$ and complete the square in $\sqrt g$ using $u\le0.0331-6.77g$ to obtain
\[
 m+1.34p+\tfrac89h\le2.34u+1.258\sqrt g
 \le2.34(0.0331)+\frac{1.258^2}{4\cdot2.34\cdot6.77}<1/9 .
\]
\end{proof}

\subsection{Red edges within \texorpdfstring{$P$}{P}}
For $a\in P$ put $\delta_a=s-d_a$. Set
\[
 B_*=\sum_{a\in P}^*\delta_a,\qquad \Delta=pl_{\mathrm h}-e(P,L_{\mathrm h}),\qquad T=s-2m .
\]
Thus $r^2B_*$ counts noncontacts in $P\times S$ and $r^2\Delta$ counts missing red edges between $P$ and $L_{\mathrm h}$. By \eqref{eq:2}, $T\ge0.4028$ and $s/T\le0.469/(0.469-2\cdot0.0331)<1.17$.

\begin{lemma}[Internal edges]\label{localinternal}
We have
\begin{equation}
 T e(P)\le p\left(3B_*+J+2\sum_{v\in L_0\cup L_{\mathrm s}}^*(s-d_v)\right)
 +\min\{psl_{\mathrm h},2s\Delta\}. \label{eq:5}
\end{equation}
\end{lemma}
\begin{proof}
Fix a red edge $ab$ in $P$ and $Q=\{y,y'\}\in S$ contacted by both endpoints, say $ay$ red. Classify the witness of $ay$ by the first applicable condition.
\begin{enumerate}
\item It occupies a cell from $a$ to $M$.
\item It occupies a cell counted by $J$ or a nonred cell from $Q$ to some $v\in M$ not contacting $Q$. Call the latter cell eligible.
\item It is an A witness $yat$ with $t\in Y$.
\end{enumerate}
Every nonred cell $yv$ of this witness with $v\in M$ is eligible. A contact would require $vy'$ red, forcing $yv$ to belong to the distinct witness of $vy'$ by the target pair property. We check all five orientations up to reversal.

\emph{Type A.} In $ayt$, occupancy of $at$ excludes $t\in X$. If $t\in Y$, then $t=y'$ by the blue matching and either $aby'$ or $abyy'$ violates privacy, according to the contact of $b$. Thus $t\in M$, giving class 1. In $yat$, blue $at$ excludes $t\in X$. Then $t\in M$ gives class 2 and $t\in Y$ gives class 3, with $t$ outside $Q$ since $yt$ is occupied.

\emph{Type B.} In $ayvt$, occupancy of $av,at$ excludes $X$ and the simple blue path $yvt$ cannot lie in $Y$, giving class 1. In $yavt$ either of $v,t$ in $X$ or $M$ gives class 2 via $yv,yt$. If both lie in $Y$, they are blue mates outside $Q$. The cells $yv,yt$ force both to be terminals for a common user of their pair and $Q$, impossible.

\emph{Type C.} In $vayz$ the occupied $az$ excludes $z\in X$ and gives class 1 if $z\in M$. Otherwise $z=y'$ and blue $va$ excludes $v\in X$. If $v\in Y$, the occupied $vy,vy'$ force both $y,y'$ to be terminals for a common user of $Q$ and the pair of $v$. Thus $v\in M$ and $vy$ gives class 2.

At each endpoint at most $rm$ contacts have class 1. Indeed, distinct contacts at that endpoint involve different red edges and hence occupy distinct cells to $M$. Two contacts at $Q$ cannot both have class 3. If both hit $y$ and the first witness is $yat$, the walk $ybat$ has length three and contains two red steps, contradicting privacy for $(y,t)$. If they hit different endpoints, take a common user of $Q$ and the pairs containing the two terminals, at most three pairs in all. The two near cells between distinct pairs force both $y,y'$ to be terminals for this user.

For every common pair with neither contact in class 1 choose one class 2 contact, breaking ties arbitrarily. Call this record of $(ab,Q)$ and the chosen contact a \emph{demand}. At least $r(s-\delta_a-\delta_b)$ pairs are common, giving at least $r(T-\delta_a-\delta_b)$ demands. Summing over unordered red edges in $P$, with degrees at most $rp$, gives
\[
 |\mathcal D|/r^3\ge Te(P)-r^{-2}\sum_{a\in P}\deg_{R[P]}(a)\delta_a\ge Te(P)-pB_*
\]
for the set $\mathcal D$ of demands. For each demand relabel the endpoints so that $ay$ is the chosen contact. Its witness fixes $a$ and $Q$ and serves at most $rp$ demands, one per possible $b$.

For each distinct chosen witness select, once for all its demands, a cell counted by $J$ if possible, and otherwise an eligible cell to $P\cup L_0\cup L_{\mathrm s}$ if one exists. These chosen cells are distinct because witnesses have disjoint occupied positions. Each noncontact $(v,Q)$ offers at most two eligible cells, one for each endpoint of $Q$. These witnesses therefore serve at most
\[
 r^3p\left(J+2B_*+2\sum_{v\in L_0\cup L_{\mathrm s}}^*(s-d_v)\right)
\]
demands. Remove all demands of these witnesses. We count the same remaining set in two ways.

\emph{First count.}
Assign two cells of $Y\times L_{\mathrm h}$ to each distinct remaining witness. For A it is $yav$ with $v\in L_{\mathrm h}$. Take $yv$ and the hole $y'v$, forced by the A rule in row $v$ along $yy'$ since $yv$ already has partner $ya$. For B it is $yavt$. Neither $v$ nor $t$ lies in $X$ by exclusion of $J$, and at least one is in $M$. For each of $v,t$ in $M$, its cell with $y$ is eligible. The priority rule therefore places it in $L_{\mathrm h}$. Since $L_{\mathrm h}$ has no neighbor in $Y$ and $vt$ is blue, both lie in $L_{\mathrm h}$. Take $yv,yt$. For C it is $vayy'$ with $v\in L_{\mathrm h}$. Take $yv,y'v$. The occupied cells are distinct by disjointness of witnesses. The hole $y'v$ determines $y$ as the mate of $y'$ in $S$ and hence determines the occupied cell $yv$. Two different A witnesses cannot use the same hole. Thus there are at most $|Y||L_{\mathrm h}|/2=r^2sl_{\mathrm h}$ witnesses, serving at most $r^3psl_{\mathrm h}$ demands.

\emph{Second count.}
For each remaining demand orient the private pair $(z,w)$ as $(y,v),(y,t),(y',v)$ in the respective cases. Let $z_0$ be the unique red neighbor of $b$ in $Q$. If $bw$ were red, then $zbw$ for $z=z_0$, or $zz_0bw$ otherwise, would be a short walk with two red steps between private endpoints. Thus $bw$ is a missing red edge between $P$ and $L_{\mathrm h}$. The triple $(b,w,z)$ determines the occupied cell $zw$, hence its witness, $a,Q$ and the demand. Each missing edge therefore accounts for at most $|Y|=2rs$ demands, giving at most $2r^3s\Delta$ in total. Together with the count of the removed demands this gives
\[
 \begin{aligned}
 Te(P)-pB_* &\le |\mathcal D|/r^3\\
 &\le p\biggl(J+2B_*+2\!\!\sum_{v\in L_0\cup L_{\mathrm s}}^*(s-d_v)\biggr)
       +\min\{psl_{\mathrm h},2s\Delta\}.
 \end{aligned}
\]
Adding $pB_*$ proves \eqref{eq:5}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{stability}]
The sets $X,Y$ are red-independent, $e(X,P)=0$ and $e(P,Y)=ps-B_*$. By \eqref{eq:3}, $e(P,L)\le pl-\Delta$ and $2e(L)\le l^2$, we have
\[
 \begin{aligned}
 |R|/r^2
 &=2s+l-D+2ps-2B_*+2\sum_{v\in L}^*d_v+2e(P)+2e(P,L)+2e(L)\\
 &\le(1+p)(2s+l)+ml-l_0-\beta l_1-\tfrac{2(2-h)}9l_{\mathrm s}\\
 &\qquad+2\sum_{v\in L}^*d_v+2e(P)-2B_*-2\Delta-\tfrac23J .
 \end{aligned}
\]
Insert \eqref{eq:5}. Since $3p\le T$ by \eqref{eq:2}, the coefficients $6p/T-2$ of $B_*$ and $2p/T-2/3$ of $J$ are nonpositive. Since $0<T\le s$, bounding the minimum by a convex combination with weight $T/(2s)$ on the second term gives
\[
 \tfrac2T\min\{psl_{\mathrm h},2s\Delta\}-2\Delta\le(2s/T-1)pl_{\mathrm h}.
\]
For $L_{\mathrm h}$, $d_v=0$ and the remaining coefficient $m+(2s/T-1)p-\beta$ is nonpositive by \eqref{eq:4}. For $v\in L_0\cup L_{\mathrm s}$ put $C_v=m+2d_v+(4p/T)(s-d_v)$. On $L_0$, $d_v\le0.68s$ gives $C_v\le0.0331+1.36(0.534)+4(1.17)(0.0331)<1$. On $L_{\mathrm s}$ use $2-4p/T>0$, $d_v\le0.348s$, $4(1.17)(0.652)\le3.052$ and $1.572^2>2(10/9)^2$ to obtain
\[
 \begin{aligned}
 C_v+\tfrac{10}{9}h&\le m+0.696s+3.052p+\tfrac{10}{9}h
 \le0.696(0.534)+4.052u+1.572\sqrt g\\
 &\le0.696(0.534)+4.052(0.0331)+\frac{1.572^2}{4\cdot4.052\cdot6.77}<5/9.
 \end{aligned}
\]
Here $h\le u-p+\sqrt{2g}$, $m,p\le u$, and we completed the square using \eqref{eq:2}. Thus $C_v\le\beta+2(2-h)/9$ on $L_{\mathrm s}$. All contributions beyond $(1+p)(2s+l)$ are nonpositive in total, so
\[
 |R|/r^2\le(1+p)(2s+l)\le(1+p+2s+l)^2/4=n^2/(4r^2).
\]
\end{proof}

\section{Proof of Theorem~\ref{main}}\label{last}
By Lemma~\ref{reduce} it suffices to prove that $\lambda\le1/4$. Suppose to the contrary that $\lambda>1/4$. Choose admissible templates with densities tending to $\lambda$ and apply the construction of Section~\ref{match} with $q\to\infty$. The new densities $\rho_n=|R|/n^2$ still tend to $\lambda$. Choose the witnesses and pass to a subsequence on which all the frequencies converge. By Proposition~\ref{coarse},
\[
 1/4<\lambda<0.2501,\qquad a>0.124 .
\]
Indeed, the first alternative of the proposition would give $\lambda=1/4$. We shall apply Lemma~\ref{stability} to the matching associated with a single A witness. For this we need bounds valid simultaneously at all vertices.

\subsection{Varying the multiplicities of the vertices}
Call the two vertex sets obtained by cutting a witness at its red edge its \emph{sides}. Let $A(U)$ count the sides contained in $U$, including singletons and counting multiplicities over witnesses. Thus $A(V)=|R|=n^2\rho_n$.
\begin{lemma}\label{variation}
For every vertex set $U$ of a layered template,
\begin{equation}
 A(U)\le n|U|\left(\lambda+\sqrt{\lambda(\lambda-\rho_n)}\right). \label{eq:6}
\end{equation}
\end{lemma}
\begin{proof}
Let $\eta$ be a positive rational number. Choose a positive integer $D$ so that $H(v)=D(1+\eta\ind_U(v))$ is an integer for every $v$. Replace $v$ by $v_1,\ldots,v_{H(v)}$. For a blue step $xy$, including a loop, take all steps $x_i y_i$ for which both copies exist. For a red edge $xy$ let $P_x,P_y$ be the sides of its witness containing $x,y$, respectively. Take $x_i y_j$ whenever $i\le\min_{v\in P_x} H(v)$ and $j\le\min_{v\in P_y}H(v)$. Then the witness lifts with subscript $i$ on $P_x$ and $j$ on $P_y$. Any competing short walk containing red projects to one with just the prescribed red step. As the blue steps preserve subscripts, that step must be $x_i y_j$. Thus the new template is admissible, whether or not it is layered.

After division by $D$ the order is $n+\eta|U|$. Each side contributes a factor $1+\eta$ if contained in $U$ and 1 otherwise. Twice the product of these factors gives the contribution of an edge to the ordered red count divided by $D^2$. Omitting the nonnegative quadratic terms on the left gives
\[
 \rho_n n^2+2\eta A(U)\le\lambda(n+\eta |U|)^2 .
\]
By continuity this holds for real $\eta>0$. For nonempty $U$ minimize
$(\lambda-\rho_n)n^2/(2\eta)+\lambda\eta |U|^2/2$ over $\eta>0$, taking $\eta=(n/|U|)\sqrt{(\lambda-\rho_n)/\lambda}$ if $\rho_n<\lambda$ and the limit at zero otherwise. For the empty set the claim is immediate.
\end{proof}

Write $L_n=\lambda+\sqrt{\lambda(\lambda-\rho_n)}$ and $F(v)=\sum_{i>0} f_i(v)$. Then $nF(v)$ counts the sides containing $v$. The singleton sides at $v$ give $n(f_1(v)+f_4(v))=A(\{v\})\le nL_n$. For $U=\{v:F(v)<L_n\}$, the sum $n\sum_{v\in U}F(v)$ counts sides meeting $U$ at least once, with multiplicity equal to their number of vertices in $U$. Hence
\[
 n\sum_{v\in U}F(v)\ge n^2\rho_n-A(V\setminus U)\ge n^2\rho_n-n(n-|U|)L_n .
\]
Thus $n^{-1}\sum_v(L_n-F(v))_+\le L_n-\rho_n=o(1)$. This controls the mean shortfall, without a pointwise lower bound on $F$.
Eventually $1/4<L_n<0.251$, so $1000(f_1+f_4)-251\le0$ and $(1-4F)_+\le4(L_n-F)_+$. After multiplying $1000(f_1+f_4)-251$ or $1-4F$ by a weight in $[0,1]$, the limiting average is therefore nonpositive whenever it exists. Take $f_i(v)f_j(v)$ or $\ind_{l(x,v)=l}f_i(x)$, averaging also over $x$ in the latter case. Using $\boldsymbol b^{\mathsf T}f(v)=1$ to expand constants gives
\[
 \sum_k h_k Z_{ijk}\le0\quad(0\le j\le i\le9),\qquad
 \sum_k h_k W_{lik}\le0\quad(0\le l\le14,\ 0\le i\le9)
\]
for each of $h_k=1000\ind_{k\in\{1,4\}}-251b_k$ and $h_k=b_k-4\ind_{k>0}$. These $2(55+150)=410$ inequalities are used only for a maximizing sequence.

\subsection{The matching at a vertex}
Fix an A witness $xyz$. Let $S_0$ consist of the pairs used by $x$ and let $X_0$ be the set of users of $\{y,z\}$. By Section~\ref{users}, $S_0$ is a matching and $V(S_0)\cap X_0=\varnothing$. Apply \eqref{eq:6} to $\{x\}$ and $\{y,z\}$. Since eventually $L_n<0.2501$, we get
\begin{equation}
 s_0=f_1(x)\le0.2501,\qquad k_0+f_1(y)+f_1(z)\le0.5002. \label{eq:7}
\end{equation}
Indeed, the users give $nk_0$ two-vertex sides in $\{y,z\}$, in addition to the $n(f_1(y)+f_1(z))$ singleton A sides at $y,z$. The estimates hold for every A witness.

Write $\mathcal U=\{(0,2,4),(0,4,2)\}$ and $I=\{1,3\}$. Use the triple $d$ from Section~\ref{gamma} for all vertices, before layer exclusions, and write $d(w)_1$ for its first coordinate. Then $v\in X_0$ exactly when $d(v)\in\mathcal U$, and $w\in V(S_0)$ exactly when $d(w)_1\in I$. Indeed distinct users have a hole between them and the diagonal is a hole. Conversely the two outgoing A positions from $v$ to $y,z$ must be partners by the A rule along $yz$. Let $\widehat g_0$ count the positions $(v,w)\in X_0\times V(S_0)$ with $L_8(v,w)\notin I$, divided by $n^2$. Each missing incidence contributes at least one such position. Otherwise its two endpoints would be outgoing A positions in the same row and hence partners. Since $S_0$ is a matching these cells are distinct for distinct missing incidences. Used pairs contribute nothing, so $g_0\le\widehat g_0\le2g_0$.

For all sufficiently large $n$ we have $\rho_n>1/4$. By \eqref{eq:7} and the contrapositive of Lemma~\ref{stability}, $1-k_0-2s_0+14\widehat g_0>0.016$ at every A witness. To sum these inequalities put
\[
\begin{aligned}
 U_1&=\sum_{d,d',t}\Gamma(d,d',t)
       (1-\ind_{d\in\mathcal U}-\ind_{d_1\in I}),\\
 U_2&=\sum_{d,d',t}\Gamma(d,d',t)
       \ind_{d\in\mathcal U}\ind_{d'_1\in I}\ind_{t\notin I}.
\end{aligned}
\]
Sum over ordered patterns. With weight $1/n^2$ per A witness, $U_1$ is the limit of the sum of $1-k_0-2s_0$, since $|V(S_0)|=2ns_0$, and $U_2$ that of $\widehat g_0$. Omitting layers costs $O(1/q)$ uniformly per witness. The total weight tends to $a$, and the strict inequality may become equality in the limit. Hence
\begin{equation}
                 U_1+14U_2\ge0.016a\ge0.001984. \label{eq:8}
\end{equation}

\subsection{Two vertices using the same pair}
If $d=d(v)\in\mathcal U$, use $v$ as the new source and $x$ as the first external vertex. Its new pattern remains $d$. For $d=(0,2,4)$ the new root is $vyz$ and the pattern of $w$ becomes $(t,d'_2,d'_3)$. For $d=(0,4,2)$ the new root is $vzy$ and the pattern becomes $(t,d'_3,d'_2)$. The color between the new external vertices is $d'_1$. This is an involution on actual configurations and preserves the layer restrictions. Equate the corresponding frequencies, treating absent patterns as zero. There are 327 ordered patterns in the domain and 132 equations after the existing external symmetry and omission of trivial or duplicate comparisons.

Fix $d$ and two distinct indices $i,j$ in the ordered list $x,y,z,v$. Put $r=(d'_1,d'_2,d'_3,t)$. For each $e\in\{1,3\}$,
\begin{equation}
 \sum_{d',t}\Gamma(d,d',t)\ind_{r_i\in I}
       (2\ind_{r_j\in\{e,2,4,5\}}-1)\le0. \label{eq:9}
\end{equation}
Fix the root and $v$, and write $p,p'$ for rows $i,j$. The columns $w$ with $L_8(p,w)\in I$ come in target pairs used by $p$. The two ends of a pair are in the same layer, so both are retained or both omitted. At most one entry of row $p'$ on the pair can lie in $\{e,2,4,5\}$. Indeed, if both qualify and one is an A position, the A rule makes them partners with common source $p'$, of colors $1,3$. Only one qualifies. Otherwise both have color 5 and are red, contrary to the target pair property in Section~\ref{users}. Each pair therefore contributes at most zero.

There are $54\cdot4\cdot3\cdot2=1296$ choices. After terms in the same variable have been collected, rows with no positive coefficient follow from nonnegativity alone. Keeping the others leaves 803 inequalities.

\subsection{Completion of the proof}
The last certificate uses $132$ source interchanges, $410$ inequalities from variation and $803$ instances of \eqref{eq:9}. The lower bound \eqref{eq:8} is used only after this calculation and is not among its constraints. Since $a>0.124$ and $\Phi<0.002$, the last row of Table~\ref{regions} applies. Its region is a simplex in the nonnegative coordinates $(\rho-1/4,B,C)$, cut out by $\Phi\le0.002$. Indeed $a\ge0.124$ and $4a+3B+4C=2\rho+B+2C\le0.5042$ there. Its vertices in the original coordinates are
\[
 (0.124,0,0.002),\quad(0.124,0.002,0),\quad(0.125,0,0),\quad(0.12505,0,0).
\]
The minimum of the ten polar entries is $151353/500000000$, attained, for example, on the diagonal at $(0.124,0,0.002)$. The two tests and \eqref{eq:8} now give
\[
 0.000302706\ \le\ Q_{\file{g}}(x)=q_{\file{g}}(x)+0.016a
 \ \le\ 0.016a-(U_1+14U_2)\ \le\ 0 .
\]
This contradiction proves $\lambda\le1/4$. The result now follows from Lemma~\ref{reduce} and the second construction in Section~1.\hfill$\square$

\section*{Data and code availability}
The six integer certificates, source code, verification logs, and instructions for reproducing the computations are available from the authors upon reasonable request.

\section*{Disclosure on AI Use}
The authors used OpenAI's ChatGPT in developing arguments, writing and testing the verification code, and preparing the manuscript. The authors assume responsibility for all content.

\end{document}